\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,hmargin=24mm,vmargin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={A solution to the Motzkin--Schmidt strip problem},
  pdfsubject={A proof by counting pairs},
  pdfauthor={}
}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\I}{\mathcal I}
\newcommand{\Y}{\mathcal Y}
\newcommand{\B}{\mathcal B}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\width}{\operatorname{width}}
\newcommand{\dens}{\operatorname{dens}}

\title{A solution to the Motzkin--Schmidt strip problem}
\author{}
\date{December 11, 2026}
\makeatletter
\renewcommand{\maketitle}{%
  \begingroup\centering
  {\huge\@title\par}
  \medskip
  \@date\par
  \endgroup}
\makeatother

\begin{document}

\maketitle

\begin{abstract}
We prove the Motzkin--Schmidt conjecture. Among any $N$ points in the
unit square, three lie in a strip of width $o(1/N)$. We view the
projected points as particles moving on a line. Counting pairs at
their crossings gives an identity that controls the scales at which
their velocities coalesce.
\end{abstract}

\bigskip
\begingroup
\setlength{\fboxsep}{11pt}
\noindent\fbox{%
\begin{minipage}{\dimexpr\linewidth-2\fboxsep-2\fboxrule\relax}
\small
\setlength{\parskip}{5pt}
\textbf{Contributor's note.} I claim no credit, in any way, for this result.
I am posting it here to share it with the community, and I invite
any interested mathematician to collaborate with me towards a deep understanding of this
(at first glance, quite elegant) proof. In doing so, my aim is threefold:
\begin{itemize}[leftmargin=1.6em,labelsep=.6em,topsep=0pt,parsep=0pt,itemsep=3pt]
\item \emph{Democratize access to frontier models.} I am fortunate to be at
an institution that provides me with access to frontier models, but I strongly
believe that this should not give me an edge in research.

\item \emph{Encourage collaboration.} We must shift our efforts towards
the human dimensions of our \mbox{mathematical work}. Let's pool our
resources to obtain theorems, then work together \mbox{to understand them.}

\item \emph{Devalue claims of priority.} We are clearly past the point where
being the first to solve a conjecture should be considered a meaningful
reflection of mathematical understanding.
\end{itemize}
Much has been written about all of this. It is time we started acting
differently. To this end, I~share~this~manuscript.

I obtained this result with ChatGPT Astra~6.3 while using it to explore
the following well-known question \cite{Shiffman15,TZ02,Zelditch17}: \emph{On~$\mathbb{S}^2$, does there exist a
sequence of $L^2$-normalized eigenfunctions whose eigenvalues tend to
infinity while their $L^\infty$ norms stay uniformly bounded?}
Josef Greilhuber and I have long thought about this question, and in
particular about how it relates to our results in~\cite{GS26}. This
problem naturally connects to the  Bourgain's strip problem~\cite[p.~957]{Varju21},
which then leads us to the Motzkin--Schmidt conjecture, from
the early 1960s~\cite{Beck02,BG26}. Its solution is presented below. All text, other than that in this box, is AI-generated.

\hfill -- Romain Speciel\quad
\href{mailto:rspeciel@stanford.edu}{\texttt{rspeciel@stanford.edu}}\par
\end{minipage}}\par
\endgroup

\section{Introduction}

Project $N$ points in the unit square orthogonally onto a line.
In any prescribed direction, three of the points project into an
interval of length $O(1/N)$. Indeed, the sum of the spans of consecutive
triples is at most twice the length of the projected square.
Equally spaced projections show that this order is sharp. Can we
improve on it by choosing the direction after seeing the configuration?

A strip of width $w\ge0$ is the inverse image of a closed interval of
length $w$ under such a projection. For a finite set $Q\subset\R^2$,
let $\width(Q)$ denote the least width of a strip containing $Q$.
For $N\ge3$ put
\[
 \Phi_3(N)=\sup_{\substack{P\subset[0,1]^2\\ \#P=N}}
              \ \min_{\substack{Q\subset P\\ \#Q=3}}\width(Q).
\]
Projection onto a coordinate axis thus gives $\Phi_3(N)\le 2/(N-2)$.

\begin{theorem}[Motzkin--Schmidt conjecture]\label{thm:main}
For every $\varepsilon>0$ and all sufficiently large $N$, every set of
$N$ points in the unit square has three points in a strip of width at
most $\varepsilon/N$. Equivalently,
\[
                        \lim_{N\to\infty} N\Phi_3(N)=0 .
\]
\end{theorem}

\paragraph{Background.}
In 1951 Roth~\cite{Roth51} proved that among any $N$ points in the unit
square three span a triangle of area $o(1/N)$, answering a question of
Heilbronn. The least width of a strip containing a triangle is its
shortest altitude, $2A/L$, where $A$ is its area and $L$ the length
of its longest side. A triangle of small area may simply have three
nearby vertices, so Roth's result alone gives no such bound on the
width.

Motzkin posed the strip problem in the early 1960s, and W.~M.~Schmidt
posed it independently some years later~\cite{Beck02,BG26}.
The conjecture is recorded in \cite[\S11.2, Conjecture~5]{BMP05}
and \cite[\S7, Conjecture~1]{CPZ23}.
Beck~\cite{Beck90} proved it for $N=m^2$ points placed one in each open
cell of the $m\times m$ square grid. He announced a logarithmic saving
for arbitrary sets in 2002~\cite{Beck02}, but later reported a gap in the
argument~\cite[p.~2]{BG26}. In the unrestricted problem, Bhowmick
and Gottwald~\cite[Theorems~1.1 and~1.2]{BG26} proved
\[
 10^{-13}N^{-194/103}\le \Phi_3(N)\le \frac{3/4+o(1)}{N}.
\]

One can also fix the width and ask how many points a strip must contain.
In a lattice formulation due to Carbery~\cite[pp.~532--533]{Carbery09},
must a subset of $\{1,\ldots,M\}^2$ with at most two points in every
strip of width one have size $o(M)$? Rescaling and rounding show that
this is equivalent to Theorem~\ref{thm:main}~\cite[\S6.3]{BG26}.

In 2013 Bourgain asked whether there is an absolute constant $C$ such
that, for every $N$, one can place $N$ points in the unit square with
at most $C$ in every strip of width $1/N$~\cite[p.~957]{Varju21}.
The motivation came from a possible construction of uniformly bounded
spherical harmonics by superposing Gaussian beams on $\mathbb{S}^2$.
For well-separated poles, Han~\cite[Theorem~1.2]{Han26} controls
the sup norm of the normalized sum by the maximal number of poles
near a great circle. On a small spherical cap, central projection takes
great-circle arcs to line segments and distorts distances by bounded
factors, leading to the planar strip problem~\cite[\S2]{Stein18}.

The maximum number of points in a strip of width $1/N$ tends to
infinity uniformly over all configurations precisely when the analogue
of Theorem~\ref{thm:main} holds for every fixed $k\ge3$ in place of
three~\cite[\S7, Question~3]{CPZ23}, \cite[\S6.2]{BG26}. Indeed, a strip
of width $1/N$ containing more than $m(k-1)$ points can be divided into
$m$ equal strips, one of which contains at least $k$ points. The converse
follows by taking $\varepsilon=1$.

\paragraph{Proof outline.}
We view $y+tx$ as the position of a particle of velocity $x$.
A sequence of counterexamples would give, after rescaling and
randomizing the projection, a stationary family in which no open unit
interval ever contains three particles. A change of variables lets us
prescribe the positions of two particles while keeping the configuration
at their crossing fixed. For distinct velocities we use this freedom
to bring neighbours in velocity order close together. They then force
long gaps more often than a second-moment estimate permits. Velocities
can coalesce in the limit, so we examine each pair on the scale of its
own velocity gap. A weighted pair count shows that each particle
occurs at only finitely many such scales, reducing the problem to
distinct velocities.

\section{Distinct velocities}\label{sec:distinct}

A point $(x,y)$ represents a particle with position $y+tx$ at time $t$.
We call its trajectory a line, with velocity $x$ and offset $y$.
A family of lines has \emph{depth two} if at every time each open unit
interval contains at most two positions, counted with multiplicity.
Equivalently, the positions of any three lines span an interval of
length at least one at every time. In particular, while two lines stay
less than one unit apart, no third line can cross either of them.

Suppose that no strip of width $\delta>0$ contains three points of a
set $P$. Then the lines $(x,y/\delta)$ for $(x,y)\in P$ have depth two.
Indeed, restricting $y/\delta+tx$ to a unit interval cuts out a strip
of width $\delta/\sqrt{1+\delta^2t^2}$. This observation applies in
any orthonormal coordinates.

\subsection*{Prescribing two offsets}

Fix two lines $i,j$ with $x_i\ne x_j$. At the instant they meet, the
position of any line $k$ relative to their common position is
\begin{equation}\label{eq:cross}
 h_k=y_k-(1-z_k)y_i-z_k y_j,\qquad
 z_k=\frac{x_k-x_i}{x_j-x_i}.
\end{equation}
The \emph{crossing data} $\xi_{ij}$ consist of the lines $(x_k,h_k)$
with the ordered pair $i,j$ distinguished. Changing the origins of
time and space allows us to prescribe $y_i,y_j$ arbitrarily without
changing $\xi_{ij}$. The other offsets are then determined by
\eqref{eq:cross}. In particular, when $x_k$ lies between $x_i$ and
$x_j$, the displacement of $y_k$ is a convex combination of the two
prescribed displacements.

A random family is \emph{stationary} if its law is invariant under
common translations of the offsets. We will use a stronger property
of the expected counts of ordered pairs. For any condition on the
crossing data, the expected number of pairs satisfying it is
proportional to the area allowed for the two offsets. More precisely,
we require a finite measure $Q$ on the crossing data such that
\begin{equation}\label{eq:pair}
 \E\sum_{i\ne j}\ind_D(y_i,y_j)G(\xi_{ij})
       = |D|\int G\dd Q
\end{equation}
for every bounded Borel set $D\subset\R^2$ and nonnegative measurable
function $G$. We first show why this identity is incompatible with
depth two when the velocities are distinct.

\begin{proposition}\label{prop:distinct}
A stationary random family of depth two with pairwise distinct
velocities satisfying \eqref{eq:pair} is almost surely empty.
\end{proposition}

\subsection*{Pairs that stay close}

The geometric ingredient is a bound on the number of pairs that
remain close for a long time. If there were many such pairs, their
inability to cross would force them onto a Lipschitz graph after
rescaling. Projection onto a normal to the graph then gives a
contradiction. We write $\lesssim$ for an inequality up to a constant
independent of the parameter tending to its limit.

\begin{lemma}\label{lem:graph}
In a family of depth two, consider disjoint pairs in
$|x|\le A$, $|y|\le AT$ satisfying
\[
                 |\Delta y|<1/4,\qquad |\Delta x|\le C/T .
\]
Choose one representative from each pair. If each velocity interval
of length $1/T$ contains at most $M$ representatives, the number of
pairs is $o(T)$ as $T\to\infty$, uniformly for fixed $A,C,M>0$.
\end{lemma}

\begin{proof}
Suppose otherwise. Put $u_i=y_i/T$ for each representative.
Along a sequence $T\to\infty$ the measures
$T^{-1}\sum_i\delta_{(x_i,u_i)}$ have a nonzero weak limit $\sigma$
after passage to a subsequence. Indeed, their supports lie in a fixed
square and their masses are bounded by depth two.

Every one-dimensional projection of $\sigma$ has bounded density.
For the projection $u+tx$, an interval of length $r$ receives mass at
most $(2Tr+4)/T$ before passage to the limit, by depth two at time
$Tt$. For the projection onto $x$ the corresponding bound is
$M(Tr+2)/T$ by hypothesis. These projections exhaust all directions.

Each representative stays within $1/2$ of its partner for
$|t|\le T/(4C)$. Thus no two representatives can meet during this
time, which gives
\[
                    |x_i-x_j|\le 4C|u_i-u_j|.
\]
This inequality persists on the support of $\sigma$, so the support
lies on a Lipschitz graph $x=f(u)$. Extend $f$ to a Lipschitz
function on $\R$. Choose a point $u_0$ of differentiability of $f$
which is also a Lebesgue point of positive density for the $u$-marginal.
The graph over $|u-u_0|\le r$ carries mass $\gtrsim r$, yet its
projection onto the normal to the tangent at $u_0$ lies in an
interval of length $o(r)$. This contradicts the projection bound.
\end{proof}

\subsection*{Proof of Proposition~\ref{prop:distinct}}

We recall a fact about any stationary collection of offsets with at
most two in every open unit interval. For a subfamily $A$ write
$N_A(W)$ for the number of its offsets in $W$. Whenever the choice
of $A$ commutes with translations, the spatial ergodic theorem gives
\begin{equation}\label{eq:erg}
 \lim_{T\to\infty}\frac{N_A([-T,T])}{2T}
   =\E\bigl[N_A([0,1))\mid\mathcal F_{\mathrm{inv}}\bigr]
   \quad\text{almost surely},
\end{equation}
where $\mathcal F_{\mathrm{inv}}$ denotes the translation-invariant
events. Indeed, one can average the translates of the unit count,
since only the two ends of the interval contribute a bounded error.
On the event where this density vanishes, $A$ is empty almost surely,
as is seen by considering all integer translates of $[0,1)$. In
particular a stationary family cannot be finite and nonempty.

Suppose now that the family in Proposition~\ref{prop:distinct} is
nonempty with positive probability. Since the velocities are distinct,
some two bounded intervals $I,J$ with rational endpoints and
$d=\dist(I,J)>0$ are both represented with positive probability.
We use $I,J$ also to denote the corresponding subfamilies. We will
bring pairs of $I$-lines close together and use the $J$-lines to
detect the long intervals that these pairs exclude.

\paragraph{Empty intervals.}
Let $\lambda_J$ be the density in \eqref{eq:erg} for $J$.
Condition on $\lambda_J\ge c$ for some $c>0$ small enough that
$I$ is still represented with positive probability. The new law is
stationary and satisfies \eqref{eq:pair} with a new $Q$. Indeed, for
each fixed pair $i,j$ the difference $h_k-y_k$ is bounded as $x_k$
ranges over $J$. Thus $\lambda_J$ can be computed from the crossing
data, and the indicator of the conditioning event can be absorbed
into $G$.

Write $\rho_I,\rho_J>0$ for the expected unit counts under this law.
For any bounded, compactly supported real function $f$ of integral
zero, \eqref{eq:pair} gives
\[
 \E\left(\sum_{x_i\in J}f(y_i)\right)^2=\rho_J\int_{\R} f^2.
\]
Indeed, the off-diagonal contribution is a constant times
$(\int f)^2$, and stationarity gives the diagonal term.
For a bounded interval $W$ of positive length take
$f=\ind_W/|W|-\ind_{[-R,R]}/(2R)$ and let $R\to\infty$.
Depth two gives bounded convergence, hence
\begin{equation}\label{eq:hole}
 \E\left(\frac{N_J(W)}{|W|}-\lambda_J\right)^2
       =\frac{\rho_J}{|W|},\qquad
 \Prob\{N_J(W)=0\}\le \frac{\rho_J}{c^2|W|}.
\end{equation}

\paragraph{Consecutive velocities.}
For large $T$ consider pairs $x_i<x_j$ in $I$ satisfying
\begin{equation}\label{eq:consecutive}
 x_j-x_i\le C/T,\qquad
 |h_k|>T\quad\text{whenever }x_i<x_k<x_j .
\end{equation}
The second condition means that at the crossing no line of intermediate
velocity lies within distance $T$. Both conditions are visible in
$\xi_{ij}$ and hence survive a change of the two offsets.

Order the $I$-lines with offsets in $[-3T,3T]$ by velocity. Count
consecutive pairs with both offsets in $[-2T,2T]$. Each line in the
outer two intervals eliminates at most two pairs, so the expected
count is at least
\[
             6T\rho_I-1-2(2T\rho_I)=2T\rho_I-1.
\]
These pairs satisfy the second condition in \eqref{eq:consecutive}.
Indeed, an intermediate line with $|h_k|\le T$ would have
$|y_k|\le 3T$ by interpolation. At most $|I|T/C$ pairs fail the
first condition, since the velocity gaps have disjoint interiors.
Fix $C$ sufficiently large. We have found $\gtrsim T$ pairs in
expectation.

\pagebreak[3]
Now impose the same crossing conditions \eqref{eq:consecutive} with
the offsets restricted to
\begin{equation}\label{eq:close}
 |y_i|,|y_j|\le aT,\qquad |y_i-y_j|<1/4,\qquad
 a=\min\{1/2,d/(8C)\}.
\end{equation}
The area allowed for the offsets has decreased from $16T^2$ to an
area comparable to $T$. By \eqref{eq:pair} the expected count is
therefore bounded below by a positive constant independent of $T$.
Interpolation now works in reverse. These pairs are consecutive among
the $I$-lines in $[-aT,aT]$, since an intermediate line there would
have $|h_k|\le 2aT\le T$.

\paragraph{The cost of a close pair.}
If a pair satisfying \eqref{eq:consecutive} and \eqref{eq:close}
has gap at most $b/T$,
$0<b\le C$, it stays within $1/2$ for $|t|\le T/(4b)$. Thus
\[
                N_J\bigl([-dT/(8b),dT/(8b)]\bigr)=0 .
\]
Indeed, any such $J$-line would start within $dT/(4b)$ of line $i$
and have relative speed at least $d$. It would therefore cross $i$
during this time, contrary to depth two. By \eqref{eq:hole} the
probability of seeing even one such pair is $O(b/T)$.

Fix $0<\varepsilon<C$. Pairs with gap less than $\varepsilon/T$
contribute $O(\varepsilon)$ in expectation, since by consecutiveness
there are only $O(T)$ pairs in the window. For the remaining pairs,
the left endpoints of the velocity gaps are $\varepsilon/T$-separated.
The pairs are disjoint, since two sharing a line would put three
offsets within an interval of length $1/2$. Lemma~\ref{lem:graph}
therefore bounds their number by $o_\varepsilon(T)$, while the
probability of seeing any is $O(1/T)$. Their expected number tends
to zero. Letting $\varepsilon\downarrow0$ contradicts the positive
lower bound and proves Proposition~\ref{prop:distinct}.\hfill$\square$

\section{A random projection}\label{sec:limit}

Suppose Theorem~\ref{thm:main} fails. For some $c>0$ and arbitrarily
large $N$ there are $N$-point sets $P_N\subset[0,1]^2$ such that every
strip of width $\delta=c/N$ contains at most two points. To derive
\eqref{eq:pair} by varying the direction and origin of a projection,
we first separate the points on the scale $\delta$.

\paragraph{Separation.}
For each fixed $C>0$, only $o(N)$ points have a neighbour within
$C\delta$. Otherwise there would be $\gtrsim N$ distinct unordered
pairs at distance at most $C\delta$ along a subsequence. For each pair
a positive proportion of rotations, depending only on $C$, give
orthonormal coordinates $(X,W)$ in which $|\Delta W|<\delta/4$.
By averaging, a single rotation works for $\gtrsim_C N$ pairs.
These pairs are disjoint, since pairs sharing a point would put
three points in a strip of width $\delta$. The lines $(X,W/\delta)$
have depth two, and every $X$-interval of length $\delta$ contains
at most two points. Lemma~\ref{lem:graph} with $T=1/\delta$ gives a
contradiction. Letting $C$ tend to infinity sufficiently slowly,
we may discard $o(N)$ points, retaining the original $\delta=c/N$,
so that
\begin{equation}\label{eq:sep}
        \min_{\substack{p,q\in P_N\\p\ne q}}\frac{|p-q|}{\delta}
                              \longrightarrow\infty .
\end{equation}

\paragraph{The limit.}
Choose orthonormal coordinates $(X,W)$ about the origin with all $X_i$
distinct. Take $(a,b)$ uniformly distributed on the rectangle
$K=[-1,1]\times[-3,3]$ and set
\[
                   Y_i=(W_i+aX_i-b)/\delta .
\]
The lines $(X_i,Y_i)$ have depth two for every $a,b$, since the normal
$(a+\delta t,1)$ has length at least one. Since $|W_i+aX_i|\le2$ on $K$,
for each fixed bounded interval $J$ and all large $N$ we have
$\Prob\{Y_i\in J\}=\delta|J|/6$. Thus the expected count in $J$ tends
to $\rho|J|$, where $\rho=c/6>0$.

Two velocities may approach each other as $N$ grows. To retain their
relative positions we keep the strict order $\prec$ of the $X_i$ and,
for every ordered pair $i\ne j$, all ratios
\[
                 z_k^{ij}=\frac{X_k-X_i}{X_j-X_i}.
\]
We allow these ratios to take limits in $[-\infty,\infty]$.

More precisely, for each integer $m\ge1$, list the points with
$|Y_i|\le m$ in the order $\prec$, recording their offsets and all
ratios on the list. Depth two bounds the length, so each list takes
values in a finite union of compact metric spaces. Pass to a
subsequential limit in law in the countable product of these spaces.
By the Skorokhod representation theorem we may realize the convergence
almost surely. The first-moment estimate on arbitrarily small
neighbourhoods of a fixed endpoint excludes points there in the limit.
Hence the lists agree under restriction almost surely. They define a
countable family $\Y=(Y_i)_{i\in\I}$ with its order and limiting ratios.
We use the same symbols for the limiting data.

The family is stationary and has intensity $\rho$. Indeed, translating
every offset by $s$ amounts to replacing $b$ by $b-\delta s$, which
changes the parameter law by $o(1)$ in total variation for each fixed
$s$. Restriction to translated windows again causes no endpoint
ambiguity. The intensity follows by bounded convergence on each window.

\paragraph{One scale for each pair.}
Use the gap between $i$ and $j$ as the unit of velocity. The points
that remain at finite distance in these units form the \emph{cluster}
\[
                      B_{ij}=\{k:|z_k^{ij}|<\infty\}.
\]
For example, suppose three velocities are $0,\varepsilon_N,1$ with
$\varepsilon_N\downarrow0$. On the scale of the outer pair the first
two velocities coincide in the limit. On the scale of the first pair
they become $0,1$ and the third escapes to infinity. The ratios
retain both configurations.

Let $\B$ be the collection of distinct clusters. Each is an interval
in the order $\prec$. In $B_{ij}$ put $v_k=z_k^{ij}$ if $i\prec j$
and $v_k=-z_k^{ij}$ otherwise, so that $v_k$ is nondecreasing in
$k$. The lines $(v_k,Y_k)$ have depth two. Indeed, an affine change
of velocities with nonzero slope merely changes the time scale and
translates all positions at each time. The condition that every
triple span an interval of length at least one thus passes to the limit.

Two points $k,l$ of $B_{ij}$ with distinct velocities generate the same
cluster, with velocities related by an increasing affine map. If their
velocities agree, $B_{kl}$ lies entirely in their common velocity level
in $B_{ij}$. Both facts follow from the identity
\[
 z_m^{ij}=z_k^{ij}+(z_l^{ij}-z_k^{ij})z_m^{kl}
\]
before passage to the limit. In the first case we can also solve for
$z_m^{kl}$. In the second case the last term tends to zero for
$m\in B_{kl}$.

Intersecting clusters are nested. Indeed, a common point can serve as
first anchor for both clusters by choosing a second anchor of different
velocity in each. If the ratio of the first gap to the second has
a finite limit, the first cluster lies in the second. Otherwise the
reciprocal gives the reverse inclusion. In particular, $B_{ij}$ is
the unique cluster in which $i,j$ have distinct velocities.

A pair with sufficiently close offsets sees the entire sample. More
precisely,
\begin{equation}\label{eq:root}
             |Y_i-Y_j|<1\quad\Longrightarrow\quad B_{ij}=\I .
\end{equation}
Indeed, if $k\notin B_{ij}$, the gap from $i$ to $j$ is negligible
compared with that from $i$ to $k$. In $B_{ik}$ the lines $i,j$ would
therefore be parallel and less than a unit apart. The crossing of
$i,k$ would violate depth two.

\pagebreak[3]
\paragraph{The pair identity in the limit.}
For $i\ne j$ the crossing data now consist of the ordered family
\[
 \xi_{ij}=\bigl((z_k,h_k)\bigr)_{k\in B_{ij}},\qquad
 z_k=z_k^{ij},\qquad h_k=Y_k-(1-z_k)Y_i-z_kY_j,
\]
with the two anchors distinguished and the induced order $\prec$
retained. Here the first and second anchors have coordinates $(0,0)$
and $(1,0)$, respectively. We claim that \eqref{eq:pair} holds for
these data with $Y_i$ in place of $y_i$.

At finite $N$, all ratios are finite and
\[
           h_k=\bigl(W_k-(1-z_k)W_i-z_kW_j\bigr)/\delta .
\]
Thus the crossing data do not depend on $a,b$. To translate the two
anchor offsets by $\alpha,\beta$ it suffices to translate $(a,b)$ by
\begin{equation}\label{eq:shift}
 \Delta a=\frac{\delta(\beta-\alpha)}{X_j-X_i},\qquad
 \Delta b=X_i\Delta a-\delta\alpha .
\end{equation}
For fixed $\alpha,\beta$ this translation tends uniformly to zero
whenever the two offsets and $a$ are bounded. Indeed,
$W_j-W_i=-a(X_j-X_i)+O(\delta)$, so \eqref{eq:sep} forces
$|X_j-X_i|/\delta\to\infty$ uniformly over these pairs.

Let $f$ be continuous and compactly supported on $\R^2$, and let $G$
be a bounded test of the crossing data. We compare
\[
     \E\sum_{i\ne j} f(Y_i+\alpha,Y_j+\beta)G(\xi_{ij})
     \quad\text{and}\quad
     \E\sum_{i\ne j} f(Y_i,Y_j)G(\xi_{ij}).
\]
Apply \eqref{eq:shift} separately to each pair in the first integral.
In the new variables the integrands agree, but the domain $K$ for
each pair is translated by its own vector. A pair contributing to the
difference has one parameter point in $K$ and both offsets bounded
at each of the two parameter points. The preceding uniform estimate
therefore confines all errors to a common shrinking neighbourhood of
$\partial K$. At each parameter point in this neighbourhood, depth
two bounds the number of pairs with offsets in the support of $f$.
The difference tends to zero.

To pass to the limit, first take $G$ to be a bounded continuous
function of finitely many sums of the form
\[
     \sum_{k_1\prec\cdots\prec k_s}
       \psi\bigl((z_{k_1},h_{k_1}),\ldots,(z_{k_s},h_{k_s})\bigr)
\]
with $\psi$ continuous and compactly supported. The tests may also
record which entries are the anchors. For bounded anchor offsets,
bounded $z_k,h_k$ imply bounded $Y_k$ by \eqref{eq:cross}. Thus only
a fixed bounded window is needed, and points with divergent ratios
leave every compact set in the crossing coordinates. The sums converge
almost surely, and depth two gives bounded convergence for the pair
counts tested above.

These tests determine the ordered crossing data. On any bounded open
box we can recover the count by approximating its indicator. If the
count is $s$, there is exactly one increasing $s$-tuple in the box,
so the tuple tests recover the whole list there. Exhausting the plane
by boxes gives the claim. By a monotone class argument the limiting
expected pair measure is invariant under all translations in the
two offset coordinates, with the crossing data fixed. Uniqueness of
Lebesgue measure gives \eqref{eq:pair}, where $Q$ is obtained by
restricting both offsets to $[0,1)$. It is finite by depth two.
Taking $D$ on the diagonal in \eqref{eq:pair} also shows that almost
surely no two offsets agree.

\paragraph{Endpoints.}
Almost surely no cluster has a first or last point in the order
$\prec$. Indeed, a first point of the entire sample, if it existed,
would give a stationary subset of size at most one, and similarly for
a last point. By \eqref{eq:root} every pair with both offsets in
$[0,1)$ generates the entire sample. Whether the generated cluster
has an endpoint is visible in $\xi_{ij}$. This event therefore has
$Q$-measure zero and, by \eqref{eq:pair} on successively larger
windows, occurs for no pair almost surely.

\section{The order of the velocities}\label{sec:rank}

We will count how many clusters contain a given point. For this we
need a way of dividing each cluster into two parts of positive density
that can be recognized at the crossing of \emph{any} pair generating
it. We first show that the order retained in the limit measures how
much of the sample lies between two points.

\begin{lemma}\label{lem:rank}
Almost surely every order interval $A\subset\I$ has a density
\[
        \dens A=\lim_{R\to\infty}
           \frac{\#\{k\in A:|Y_k|\le R\}}{2R}.
\]
This density is positive whenever $A$ contains two distinct points.
For an order interval $A$ specified within $B_{ij}$, its density can
be computed from $\xi_{ij}$.
\end{lemma}

\begin{proof}
\emph{Separation of ranks.}
Assign each point its normalized rank in the window $[-R,R]$,
\[
               p_i^R=\frac1{2R}\#\{k\prec i:|Y_k|\le R\}.
\]
We first bound the probability that two points in a fixed window
have nearly equal ranks. The difficulty is that ranks are defined at
time zero, whereas \eqref{eq:pair} only allows conditions on the
crossing data.

For $i\prec j$ let $D_R$ count the points $i\preceq k\prec j$ with
$|h_k|\le R$ in $\xi_{ij}$. If $Y_i,Y_j\in[0,R]$, then every such
intermediate index with $Y_k\in[0,R]$ has $|h_k|\le R$ by
interpolation. Thus $D_R$ dominates the difference of the ordinary
ranks of $i,j$ in this window. For each $i$ at most $sR$ successors
have rank difference at most $sR$. Counting pairs with both offsets
in $[0,R]$ by \eqref{eq:pair} gives, for $s>0$,
\begin{equation}\label{eq:rank}
 R^2 Q\{i\prec j,\ D_R\le sR\}\le sR\,\E N_{\Y}([0,R])
                               =s\rho R^2 .
\end{equation}

In the other direction, if $|Y_i|,|Y_j|\le m$ and $R\ge2m$, each
point counted by $D_{R/2}$ lies in $[-R,R]$. Hence
$D_{R/2}\le 2R(p_j^R-p_i^R)$. Applying \eqref{eq:pair} on $[-m,m]^2$
and then \eqref{eq:rank} with $R/2$ and $4s$ yields
\begin{equation}\label{eq:strict}
 \E\#\{i\prec j:|Y_i|,|Y_j|\le m,\ p_j^R-p_i^R<s\}
                           \le 16m^2\rho s .
\end{equation}

\emph{Existence of the densities.}
Take a subsequential limit in law of the sample with the bounded
marks $p_i^R$ as $R\to\infty$, using the same compactness argument
as in Section~\ref{sec:limit}. The marginal law of the sample is
unchanged. A fixed translation affects the count defining each rank
only at the ends of $[-R,R]$, changing the mark by $O(1/R)$. The
marked limit is therefore stationary. Its marks $p_i$ are nondecreasing
in the order $\prec$, and \eqref{eq:strict} shows they are strictly
increasing almost surely. Indeed, in any fixed window the expected
number of limiting ties is at most $16m^2\rho s$ for every $s>0$.

By the spatial ergodic theorem applied to continuous functions of the
marks, almost surely
\[
   \frac1{2T}\sum_{|Y_i|\le T}\delta_{p_i}
   \ \longrightarrow\
   \eta:=\E\left[\sum_{Y_i\in[0,1)}\delta_{p_i}
                     \,\middle|\,\mathcal F_{\mathrm{inv}}\right]
\]
weakly. Here one may use a countable dense set of continuous functions
on a compact interval containing all marks.

The measure $\eta$ has no atoms. Indeed, since the marks are distinct,
the stationary random measure
$\sum_i\eta(\{p_i\})\delta_{Y_i}$ has total mass at most $\eta(\R)$,
which is bounded by two. It must vanish, since all integer translates
of $[0,1)$ have the same expected mass. Taking the conditional
expectation of its mass in $[0,1)$ given $\mathcal F_{\mathrm{inv}}$ yields
\[
                         \int\eta(\{p\})\dd\eta(p)=0 .
\]
Every order interval is cut out by an interval of marks. Since every
such interval is a continuity set for $\eta$, the densities exist
simultaneously. This conclusion concerns the original sample alone.

\emph{Positivity and recovery at a crossing.}
For $i\prec j$, the difference $p_j^R-p_i^R$ now converges to the
density of the order segment $[i,j)$. By Fatou's lemma in
\eqref{eq:strict}, the expected number of pairs in $[-m,m]$ for which
this density is zero is at most $16m^2\rho s$ for every $s>0$.
Letting $s\downarrow0$ and then $m\to\infty$ proves positivity.

On an order segment between two points of $B_{ij}$ the $z$-coordinates
are bounded. Replacing $Y_k$ by $h_k$ therefore moves offsets a bounded
distance and preserves the density of the segment. Since $\eta$ has
no atoms, the density of any order interval is the supremum of the
densities of its inner segments with observed endpoints, with value
zero for an empty or one-point interval. Computing these inner
densities first recovers $\dens A$ from $\xi_{ij}$ even when the
velocities on $A$ are unbounded.
\end{proof}

\paragraph{A cut in each cluster.}
The velocities $v_i$ in a cluster $B$ are defined up to an increasing
affine map. To fix an origin and a unit, trim a small amount of
density from each end of the order. More precisely, for $n\ge1$ put
\[
 B_n=\bigl\{i\in B:
     \dens\{k\in B:k\prec i\}\ge 1/n,\quad
     \dens\{k\in B:i\prec k\}\ge 1/n\bigr\}.
\]
The sets $B_n$ increase to $B$ by Lemma~\ref{lem:rank} and the absence
of endpoints. Each $B_n$ has bounded velocities. Indeed, an inner
segment of density greater than $\dens B-1/n$ contains $B_n$,
and the velocities on that segment lie between those of its endpoints.

Choose the least $n$ for which $B_n$ contains two distinct velocities.
Send the infimum and supremum of its velocities to $0$ and $1$ by
an increasing affine map, and write $x_i$ for the resulting velocities
on all of $B$. This normalization is independent of the generating
pair. Its crossing data determine the normalized velocities, the cut
\[
 L_B=\{i\in B:x_i<1/2\},\qquad R_B=\{i\in B:x_i\ge1/2\}
\]
and the densities $\ell_B=\dens L_B$, $r_B=\dens R_B$. Both densities
are positive, since each side contains a point of $B_n$ and all
points beyond it towards the corresponding end of $B$. Every pair
across the cut generates $B$.

\section{Counting the scales}

Fix a point $i$. In each cluster containing $i$ we can pair it with
every point on the opposite side of the cut. We want the partners
from each such cluster to contribute exactly one in a long spatial
average. We therefore weight each partner by the reciprocal of the
density of its side.

For $B=B_{ij}$ set
\[
 w_{ij}=
 \begin{cases}
  1/r_B & i\in L_B,\ j\in R_B,\\
  1/\ell_B & i\in R_B,\ j\in L_B,\\
  0 & \text{otherwise}.
 \end{cases}
\]
Since $w_{ij}=w(\xi_{ij})$, the pair identity \eqref{eq:pair}
gives, for every bounded interval $W$ of positive length,
\begin{equation}\label{eq:cost}
       \frac1{|W|}\E\sum_{Y_i\in[0,1)}
                    \sum_{\substack{j\ne i\\Y_j\in W}}w_{ij}
       =\int w\dd Q .
\end{equation}
The right-hand side is independent of $W$. We bound it in a unit
interval and interpret it in a long interval.

\paragraph{The unit interval.}
Take $W=[0,1)$. By depth two, for each $j$ in this interval there
is at most one possible $i$. Moreover, by \eqref{eq:root} every such
pair generates the entire sample. Let $L,R$ be the two sides of
$\I$ if it is a cluster, and take both empty otherwise. Write
$\ell,r$ for their densities. Grouping the sum by $j$ gives
\[
 \int w\dd Q\le
    \E\left[\frac{N_L([0,1))}{\ell}
            +\frac{N_R([0,1))}{r}\right]\le2,
 \qquad 0/0=0 .
\]
Indeed, $L,R$ are stationary subsets. By \eqref{eq:erg}, conditional
on the invariant events the two numerators have expectations
$\ell,r$, respectively.

\paragraph{Long intervals.}
Take $W=[-T,T]$. For each $i$ the inner sum in \eqref{eq:cost} splits
over the clusters containing $i$, since a partner across a cut
generates that cluster with $i$ and thus occurs only once. For
instance, a cluster $B$ with $i\in L_B$ contributes
\[
             \frac{N_{R_B}([-T,T])}{2T r_B}\longrightarrow 1
\]
to the normalized sum. The same holds with the sides reversed.
Fatou's lemma now gives
\begin{equation}\label{eq:incidences}
             \E\sum_{Y_i\in[0,1)}\#\{B\in\B:i\in B\}\le2 .
\end{equation}
By stationarity, almost surely every point belongs to only finitely
many clusters.

\paragraph{Reduction to distinct velocities.}
A nonempty sample is almost surely infinite. Thus each point belongs
to at least one cluster, and the clusters containing it are nested.
In its smallest cluster the point has a unique velocity, since a
second point with the same velocity would generate a strictly smaller
cluster with it. Conversely, in any larger cluster all the points of
this smallest cluster share its velocity.

For each $B$ keep just the lines whose velocity in $B$ is unique.
Write $\mathcal L_B$ for this family in the normalized coordinates
$(x_i,Y_i)$ of Section~\ref{sec:rank}. These families partition the
sample. To obtain a stationary law on them we give each cluster the
weight $\lambda_B=\dens B$. Indeed, by Fatou's lemma and
\eqref{eq:incidences},
\[
 0<\E\sum_{B\in\B}\lambda_B
 \le\liminf_{T\to\infty}\frac1{2T}
       \E\sum_{|Y_i|\le T}\#\{B\in\B:i\in B\}\le 2.
\]
The strict inequality follows from the positive intensity of $\Y$
and the positivity of every cluster density. Thus the finite measure
\[
                     \Pi(F)=\E\sum_{B\in\B}\lambda_B F(\mathcal L_B)
\]
can be normalized to a probability. It gives positive probability
to nonempty families. It is stationary because translating all offsets
preserves the densities and hence the chosen velocity coordinates.

It remains to check \eqref{eq:pair} under this law. Every pair in
$\mathcal L_B$ generates $B$. Conversely, given $\xi_{ij}$, we can
recover $B=B_{ij}$ with its normalized velocities and density, and
decide whether both $i,j$ are retained. If so, we can also recover
their crossing data $\xi'_{ij}$ in $\mathcal L_B$, since affine changes
of velocity preserve the heights in \eqref{eq:cross}. Consequently,
integrating a pair count against $\Pi$ amounts to replacing $G$ in
\eqref{eq:pair} by
\[
    \xi_{ij}\longmapsto
      \lambda_{B_{ij}}\,\ind_{\{i,j\ \mathrm{retained}\}}G(\xi'_{ij}),
\]
with value zero if either line is discarded. The resulting crossing
measure is finite since $\lambda_B\le2$. After normalization we have
a stationary law satisfying \eqref{eq:pair} on families of depth two
with distinct velocities. Proposition~\ref{prop:distinct} forces these
families to be empty almost surely, a contradiction. This proves
Theorem~\ref{thm:main}.\hfill$\square$

\end{document}